\documentclass[11pt,a4paper]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[margin=1in,footskip=24pt]{geometry}
\usepackage{booktabs}
\usepackage{upquote}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}

\newtheorem{theorem}{Theorem}
\newtheorem{lemma}{Lemma}
\newtheorem{corollary}{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}

\newcommand{\shprod}{\mathbin{\amalg}}
\newcommand{\J}{\mathcal J}
\newcommand{\one}{\mathbf 1}
\newcommand{\coeff}[2]{(#1\mid #2)}
\title[Counterexamples for alternating multiple zeta values]{Counterexamples to completeness conjectures\\
for alternating multiple zeta values}
\author[]{Liang Hao}
\date{16 December 2026}
\hypersetup{
  pdftitle={Counterexamples to completeness conjectures for alternating multiple zeta values},
  pdfauthor={Liang Hao}
}

\begin{document}

\begin{abstract}
We disprove Zlobin's second conjecture \cite[Conjecture~2]{Zlobin} with the weight-eight identity
\[
 \zeta(6,2)=64\sum_{\epsilon,\eta\in\{\pm1\}}\zeta(6,2;\epsilon,\eta).
\]
An explicit linear functional vanishes on the full level-two double shuffle
ideal and takes value \(-1020\) on the formal difference. This difference
spans the contribution of finite distribution at weight eight, where
Bl\"umlein, Broadhurst and Vermaseren found a deficit of one without doubling
\cite[Table~5]{BBV}, as noted by Zhao \cite[\S6, p.~16]{Zhao2010}.
We also disprove the level-two clause of Zhao's published completeness
conjecture \cite[Conjecture~6.1]{Zhao2010} by separating a weight-eleven duality
identity from his standard relations, which include regularized distribution.
\end{abstract}

\maketitle

\section{Introduction}

An alternating multiple zeta value is a nested sum with a sign at each summation index. Its \emph{weight} is the sum of its denominator exponents, and its \emph{depth} is the number of summation indices \cite[\S2, arXiv v2 PDF pp.~4--5]{BBV}. Our first counterexample involves the four weight-eight, depth-two sums
\[
 \zeta(6,2;\epsilon,\eta)
 =\sum_{m>n>0}\frac{\epsilon^m\eta^n}{m^6 n^2},
 \qquad \epsilon,\eta\in\{1,-1\}.
\]
Write \(\zeta(6,2)=\zeta(6,2;1,1)\). Adding the four sums keeps only the terms with \(m,n\) both even. Rescaling those indices gives the \emph{doubling relation}
\begin{equation}\label{eq:intro-relation}
 \zeta(6,2)=64\sum_{\epsilon,\eta\in\{1,-1\}}\zeta(6,2;\epsilon,\eta).
\end{equation}
Equation~\eqref{eq:intro-relation} is a case of the finite distribution formula for any depth \cite[Proposition~2.5.2, p.~206]{Racinet}, \cite[eqs.~(2.15)--(2.16), arXiv v2 PDF p.~7]{BBV}. The use of signs \(1,-1\) is called \emph{level two}, since these are the two square roots of unity \cite[\S1.1, p.~3 and eq.~(14), pp.~10--11]{Zhao2010}.

There are two ways to expand a product of these sums. Ordering the summation indices, allowing equal indices to merge, gives the \emph{stuffle} product. Writing the sums as iterated integrals and interleaving their integration variables gives the \emph{shuffle} product. A \emph{double shuffle relation} compares the two expansions \cite[\S2, Propositions~2.3 and 2.6]{Zhao2010}. The case with one factor equal to the divergent harmonic series also gives a relation, because the divergent terms cancel in the difference \cite[Definition~7.2 and the following paragraph, p.~35]{Lille1999}.

In 1999, Jacob, Bigotte, Hoang Ngoc Minh, Oussous and Petitot included both families of comparisons in Definition~7.2. They took the ideal generated by the two families in the algebra of all formal integral words. Thus a comparison can be multiplied by an arbitrary word using shuffle. Their Conjecture~7.1 asserts that these comparisons suffice. Zlobin cites the Lille conjecture when he states Conjecture~2 for level two. The 2010 Russian journal version retains Conjecture~2 and reports a calculation through weight eight by Bigotte under that assumption \cite[Definition~7.2 and Conjecture~7.1, p.~35]{Lille1999}, \cite[preprint p.~24 and Russian version \S7, p.~82]{Zlobin}.

Bl\"umlein, Broadhurst and Vermaseren (BBV) reported the weight-eight deficit in their 2009 \emph{Multiple Zeta Value Data Mine}. With the shuffles used in their calculation, Table~5 shows one excess variable at weight eight before doubling, and zero after adding ordinary doubling \cite[Table~5, v1 PDF p.~23 and v2 PDF p.~24, and v2 PDF p.~29]{BBV}. Vermaseren gives the same threshold in his 2009 Potsdam lecture \cite[slide~23]{Vermaseren}. The Data Mine reports the contribution of the doubling family collectively. Its mention of Zlobin concerns a proposed spanning family with Fibonacci counts, and cites Zhao's 2007 preprint as reference~[71] \cite[v2 PDF pp.~64 and 78]{BBV}, \cite[Conjecture~2.9, p.~5]{Zhao2007}.

In their discussion of the earlier Lille calculations, BBV state that the relations used in the Lille group's 2002 article do not cover the doubling relation \cite[v2 PDF p.~36, discussing reference~59]{BBV}. The formal ideal in the 2002 article is generated by the comparisons in equation~(11). In its algorithm section, the same article explicitly adds distribution relations for level two and reports a weight-eight run \cite[\S\S3.3--3.4, eq.~(11) and \S4.1, pp.~277--278]{Lille2002}. The question here is whether the doubling relation follows from the formal ideal of Definition~7.2 in the 1999 preprint.

Zhao's 2007 and 2008 preprints make related completeness claims with a fuller treatment of divergence. In that treatment, divergent words are evaluated as polynomials in a variable standing for the harmonic series. A prescribed correction reconciles the two polynomial evaluations \cite[Proposition~2.7 and condition~(i), pp.~4--5]{Zhao2007}, \cite[Theorem~3.1, p.~6]{Zhao2008}. The 2010 article credits BBV for showing that finite distribution contributes at weight eight \cite[\S6, p.~16]{Zhao2010}. The formal statement of Conjecture~6.1 uses Zhao's \emph{standard relations} at level two. These include the regularized double shuffle and distribution relations, rational relations among weight-one values, and relations obtained by multiplying identities of lower weights by values. The paragraph following the conjecture still describes the level-two case using regularized double shuffle alone \cite[Definition~1.1 and Conjecture~6.1, pp.~5 and 17]{Zhao2010}.

The weight-eight deficit suggests where to look for an explicit relation. To prove that \eqref{eq:intro-relation} lies outside the full ideal, we find a linear functional that vanishes on the comparisons and on every shuffle product of positive weights. The second property handles the arbitrary multipliers in the ideal. Forgetting the signs reduces the construction to two letters. The functional has value \(-1020\) on the difference in \eqref{eq:intro-relation}. The proof of this value and the vanishing properties is independent of the Data Mine calculations.

The same functional gives a model of Zhao's preprint relations in which the doubling difference survives (Corollary~\ref{cor:zhao}). The published standard relations already include \eqref{eq:intro-relation}. For the published conjecture, we use a weight-eleven identity obtained by reversing an iterated integral under the substitution \(t\mapsto(1-t)/(1+t)\), a case of Broadhurst duality \cite[\S5.3]{BroadhurstDuality}, \cite[Theorem~1.1 and \S3.1, specialization at \(z=-1\)]{HiroseIwakiSatoTasaka}. We combine two Ihara brackets, reusing the polynomial from weight eight. Each bracket satisfies the two product conditions, and their distribution differences cancel in the chosen linear combination. The resulting functional gives a model of all four families of standard relations in which the duality difference has nonzero value (Theorem~\ref{thm:zhao-published}).

Theorem~\ref{thm:comparison} holds the stuffle and single-harmonic comparisons fixed and shows that through weight eight the shuffles used by BBV give the same relations as all shuffles of admissible inputs. The class of \eqref{eq:intro-relation} spans the contribution from finite distribution at weight eight. In Appendix~\ref{sec:reproduce} we isolate this equation in the public program and use it alone in place of the doubling family to reproduce all \(2{,}916\) published weight-eight reductions \cite[driver and weight-eight log]{BBVcode}.

In our companion paper, the odd-denominator spanning theorem proves
Zlobin's Conjecture~6 and the spanning parts of Conjectures~4 and~9
\cite[Theorem~1.1 and Corollary~1.2]{LiangSpanning}. Its numerical
dimension and basis results give Conjectures~3, 4, 5 and~9 using
Goel's dimension formula or OpenAI's period comparison inputs
\cite[Corollary~1.3 and \S6.2]{LiangSpanning}. Deligne's level-two
spanning theorem and Zlobin's equivalences already establish
Conjecture~1 \cite[Theorem~7.2]{Deligne}\cite[preprint p.~12]{Zlobin}.
OpenAI's numerical Hoffman basis theorem gives Conjectures~7 and~8
\cite[Theorem~1.2 and equation~(1.1)]{OpenAIOdd}. Together with
Theorem~\ref{thm:main}, these results resolve all nine numbered
conjectures, with the numerical inputs just specified.

\section{Words, products and the relation ideal}\label{sec:setup}

\subsection{Signed sums and their integral words}

Write \(\mathbf s=(s_1,\ldots,s_d)\) for positive exponents and \(\boldsymbol\epsilon=(\epsilon_1,\ldots,\epsilon_d)\) for signs in \(\{1,-1\}\). A signed index is the list of pairs \((s_i,\epsilon_i)\). Its word in the alphabet \(X=\{x_0,x_1,x_{-1}\}\) is
\begin{equation}\label{eq:encoding}
 W(\mathbf s;\boldsymbol\epsilon)
 =x_0^{s_1-1}x_{\epsilon_1}\,
  x_0^{s_2-1}x_{\epsilon_1\epsilon_2}\cdots
  x_0^{s_d-1}x_{\epsilon_1\cdots\epsilon_d}.
\end{equation}
Juxtaposition and the powers in \eqref{eq:encoding} mean concatenation. The sign letters record \emph{cumulative} signs, following the integral convention for colored sums \cite[Proposition~7.1, p.~34]{Lille1999}, \cite[\S2, eqs.~(6)--(7)]{Zhao2010}. For instance, exponents \((2,1)\) with signs \((-1,-1)\) give \(x_0x_{-1}x_1\). Conversely, the number of zeros just before the \(i\)-th sign letter is \(s_i-1\), and \(\epsilon_i\) is the product of the preceding and current cumulative signs, with the initial cumulative sign set to \(1\).

Let \(H\) be the rational vector space with basis all words in \(X\), including the empty word \(1\). The weight of a word is its length, and the depth counts sign letters. Let \(H^1\) be the span of \(1\) and the words ending in a sign letter. Equation~\eqref{eq:encoding} gives a bijection between signed indices and the nonempty word basis of \(H^1\). Put \(b=x_1\). A nonempty word of \(H^1\) is \emph{admissible} if its first letter differs from \(b\), or equivalently if \((s_1,\epsilon_1)\ne(1,1)\). Write \(H^0\) for the span of \(1\) and the admissible words.

Define \(Z:H^0\to\R\) by linearity, with \(Z(1)=1\) and
\begin{equation}\label{eq:z-def}
 Z\bigl(W(\mathbf s;\boldsymbol\epsilon)\bigr)
 =\sum_{n_1>\cdots>n_d>0}
   \frac{\epsilon_1^{n_1}\cdots\epsilon_d^{n_d}}
        {n_1^{s_1}\cdots n_d^{s_d}} .
\end{equation}
The outer cutoff is on \(n_1\), which specifies the limit also for conditionally convergent sums. The integral forms associated to \(x_0\) and \(x_a\), \(a=\pm1\), are \(dt/t\) and \(a\,dt/(1-at)\), respectively. The leftmost letter gives the outermost integration \cite[\S\S1.1 and 2, eqs.~(2)--(7)]{Zhao2010}. Appendix~\ref{sec:evaluation} verifies convergence and the integral formula at the endpoint.

\subsection{The two products}

The \emph{shuffle} \(u\shprod v\) is the sum of all interleavings of the letters of \(u,v\) preserving the order within each input. Identical output words are counted with their multiplicity. For the empty word \(1\shprod v=v\), and for first letters \(a,c\) the recursion is
\begin{equation}\label{eq:shuffle-rec}
 (au)\shprod(cv)=a(u\shprod cv)+c(au\shprod v).
\end{equation}
The product is commutative and associative. A shuffle of several inputs amounts to an interleaving preserving the order in each of them, independently of how the inputs are grouped. In particular \((H,\shprod)\) is a commutative algebra.

The \emph{stuffle} \(u*v\) is defined on \(H^1\) by first reading both words as lists of signed indices. Interleave those lists, also allowing a pair from one input to merge with a pair from the other. The merge rule is
\[
 (j,\epsilon)\circ(k,\eta)=(j+k,\epsilon\eta).
\]
In this recursion the letters \(a,c\) are now signed index pairs, and concatenation means joining the lists:
\begin{equation}\label{eq:stuffle-rec}
 (au)*(cv)=a(u*cv)+c(au*v)+(a\circ c)(u*v),\qquad 1*v=v.
\end{equation}
Encode each output list by \eqref{eq:encoding}. This is the signed stuffle product in Zhao's conventions, and associativity and commutativity also follow from Hoffman's general construction \cite[eq.~(5) and Theorem~2.5, p.~4]{Zhao2007}, \cite[Theorem~2.1]{Hoffman2000}. For several input lists, the terms are the ordered groups of indices, with at most one entry from each list in any group, preserving the order within each input. Each group merges by adding exponents and multiplying signs. This description counts the same terms regardless of parenthesization. Both products preserve \(H^1\): a shuffle of words ending in sign letters ends in a sign letter, and a stuffle remains a list of signed indices.

For example, the shuffle of \(x_{-1}\) with itself is \(2x_{-1}x_{-1}\). The stuffle has the signed list \(((1,-1),(1,-1))\) twice and the singleton \((2,1)\) once. Thus \(x_{-1}*x_{-1}=2x_{-1}x_1+x_0x_1\). The two products have the same weight. Both stay in \(H^0\) when the inputs are admissible. For shuffle an initial letter comes from one of the inputs, and for stuffle a merge has first exponent at least two.

The evaluation of either product on admissible inputs equals the product of the evaluations \cite[Propositions~2.3 and 2.6]{Zhao2010}. For shuffle, interleave the integration variables. For stuffle, impose the same finite cutoff on the two outer indices and sort the summation indices, identifying any equal ones. Taking the two limits gives the claimed product identities even for conditionally convergent inputs. Appendix~\ref{sec:evaluation} also treats the case with one input equal to \(b\).

\subsection{The ideal in the full shuffle algebra}

For nonempty admissible words \(u,v\) set
\begin{equation}\label{eq:generators}
 G(u,v)=u*v-u\shprod v,\qquad
 D(v)=b*v-b\shprod v .
\end{equation}
The only term beginning with \(b\) in each product in \(D(v)\) is \(bv\), with coefficient \(1\). For shuffle this term starts with the singleton \(b\) from the first input. For stuffle it takes the singleton \((1,1)\) before the admissible list. A merge cannot produce that pair. Hence \(D(v)\) belongs to \(H^0\). The identity \(Z(D(v))=0\) is the mixed comparison of Bigotte and coauthors \cite[Theorem~3.3, eq.~(11), p.~277]{Lille2002}. Appendix~\ref{sec:evaluation} gives its limit proof.

Let \(\J\) be the ideal generated by \eqref{eq:generators} in \((H,\shprod)\), as in Definition~7.2 of the Lille preprint \cite[p.~35]{Lille1999}. Concretely, it is the vector space of finite linear combinations of \(g\shprod t\) with \(g\) a generator in \eqref{eq:generators} and \(t\) an arbitrary word, including \(1\). For admissible relations we need the \emph{contraction} \(\J\cap H^0\), meaning the intersection of the ideal with the admissible subalgebra. The following description also accounts for the unrestricted multipliers in the full algebra.

\begin{lemma}\label{lem:contraction}
Let \(\J_0\) be the ideal generated by \eqref{eq:generators} inside \((H^0,\shprod)\). Then \(\J\cap H^0=\J_0\).
Moreover, \(H^1\) is a polynomial extension of \(H^0\) in the variable \(b\) for each of the products \(\shprod\) and \(*\), with the same product on the coefficients and in the extension.
\end{lemma}

\begin{proof}
Every word has a unique form \(b^i v x_0^j\), where \(b^i\) is its initial run of \(b\)'s, \(x_0^j\) its final run of \(x_0\)'s, and \(v\) is admissible or empty. The shuffle expression
\[
 b^{\shprod i}\shprod v\shprod x_0^{\shprod j}
\]
contains this word with coefficient \(i!j!\). Indeed, its initial run of \(b\)'s is at most \(i\) and its final run of \(x_0\)'s is at most \(j\). For nonempty \(v\), the first and last letters of \(v\) enforce these bounds, and for empty \(v\) the bounds follow from the number of letters of each kind. Attaining both bounds puts all \(i\) new \(b\)'s first and all \(j\) new \(x_0\)'s last. The matching interleavings are exactly the \(i!j!\) possible orders of those one-letter inputs.

Thus in each weight the expressions give a triangular change from the word basis, ordered by the sum of the two run lengths, with nonzero diagonal. Multiplication by either shuffle variable adds one to the corresponding shuffle exponent. This identifies \(H\) with a polynomial algebra over \(H^0\) in \(b,x_0\), for the shuffle product. All generators of \(\J\) lie in \(H^0\). In the polynomial algebra their ideal consists of polynomials with coefficients in \(\J_0\). Taking the constant term in \(b,x_0\) proves the contraction. Restricting to \(H^1\) gives the shuffle polynomial extension in \(b\) alone, using the same basis with \(j=0\).

For stuffle use \(b^{*i}*v\). In signed list notation, a leading \(b\) is a positive index of exponent one. Every merge has exponent at least two. To have \(i\) leading \(b\)'s, all \(i\) singleton inputs must occur before the first index of \(v\), since that index is different from \(b\) when \(v\ne1\). The coefficient of \(b^iv\) is therefore \(i!\), and every other output has a shorter leading run. The same triangular argument proves that \((H^1,*)\) is a polynomial extension of \((H^0,*)\) in \(b\).
\end{proof}

Since \(Z\) is a shuffle homomorphism on \(H^0\) and kills both families, the lemma gives \(\J\cap H^0\subseteq\ker Z\). A polynomial relation among numerical values can be expanded by shuffle into a linear combination of words in \(H^0\). This is the formulation of Zlobin's conjecture used here. It asserts the equality \(\ker Z=\J\cap H^0\).

\section{The weight-eight counterexample to Zlobin's conjecture}\label{sec:main}

\begin{theorem}\label{thm:main}
For signs \(\epsilon,\eta=\pm1\) put \(w_{\epsilon,\eta}=x_0^5x_\epsilon x_0x_{\epsilon\eta}\) and
\begin{equation}\label{eq:R}
 R=w_{1,1}-64\sum_{\epsilon,\eta=\pm1}w_{\epsilon,\eta}.
\end{equation}
Then \(Z(R)=0\), and there is a rational linear functional \(\lambda:H\to\Q\), with integer values on words, such that \(\lambda(\J)=0\) and \(\lambda(R)=-1020\). Consequently \(\J\cap H^0\subsetneq\ker Z\). This disproves Zlobin's Conjecture~2 and the level-two case of the Lille group's Conjecture~7.1.
\end{theorem}

\subsection{Why the doubling relation holds}

The four series converge absolutely, and \(Z(w_{\epsilon,\eta})=\zeta(6,2;\epsilon,\eta)\) by \eqref{eq:encoding}. Thus
\begin{align*}
 \sum_{\epsilon,\eta=\pm1} Z(w_{\epsilon,\eta})
 &=\sum_{m>n>0}\frac{(1+(-1)^m)(1+(-1)^n)}{m^6n^2}\\
 &=4\sum_{a>b>0}\frac1{(2a)^6(2b)^2}
   =\frac{Z(w_{1,1})}{64}.
\end{align*}
For later use, a \emph{positive composition} of \(n\) means a list of positive integers whose sum is \(n\). For any such \(\mathbf s\) with \(s_1\ge2\) and \(d\) entries, the same argument gives the finite distribution difference
\begin{equation}\label{eq:differences}
 R_{\mathbf s}
 = W(\mathbf s;\one)
   -2^{n-d}\sum_{\boldsymbol\epsilon\in\{1,-1\}^d}
                W(\mathbf s;\boldsymbol\epsilon),
 \qquad Z(R_{\mathbf s})=0.
\end{equation}
Here \(\one\) is the list of \(d\) positive signs. The \(2^d\) from the sign sum and \(2^{-n}\) from rescaling the even indices give the exponent \(n-d\). This is the ordinary doubling formula in the convergent range \cite[arXiv v2 PDF p.~7, eqs.~(2.15)--(2.16)]{BBV}.

\subsection{What the functional must do}

Use two letters \(x,y\), and let \(E\) be the linear map on words that replaces \(x_0\) by \(x\) and replaces either sign letter by \(y\). It preserves the shuffle product, since every interleaving of positions on the original words gives the same interleaving after replacement. Put \(y_j=x^{j-1}y\) for \(j\geq1\). On a signed index word \(E\) forgets the signs and retains the list of blocks \(y_{s_1}\cdots y_{s_d}\). It preserves stuffle on \(H^1\) because the unsigned merge of blocks is \(y_i\circ y_j=y_{i+j}\). This holds for all inputs in \(H^1\), including those beginning with \(b\), and also when an admissible input becomes a block word beginning with \(y_1\).

For a polynomial \(P\) in noncommuting letters \(x,y\), let \(\coeff{P}{w}\) denote the coefficient of \(w\), extended linearly in the second argument. We seek a homogeneous polynomial \(P\) with integer coefficients, of word length eight, such that
\begin{align}
 \coeff{P}{a\shprod c}&=0 &&\text{for all nonempty words }a,c\text{ in }x,y,\label{eq:shuffle-zero}\\
 \coeff{P}{u*v}&=0 &&\text{for all nonempty words of blocks }u,v,\label{eq:stuffle-zero}\\
 \coeff{P}{x^5yxy}&=4. \label{eq:coefficient}
\end{align}
For block words the coefficient is read after expanding each \(y_j\) as \(x^{j-1}y\).

Given these identities, define \(\lambda(w)=\coeff{P}{E(w)}\) on all of \(H\). The two vanishing identities and product preservation show that \(\lambda(g)=0\) for every \(g\) in \eqref{eq:generators}. They give the stronger statements that \(\lambda\) kills each shuffle of nonempty words in \(H\) and each stuffle of nonempty words in \(H^1\). In particular, if \(t\) is any word of positive weight, each term of \(g\shprod t\) comes from shuffling two nonempty words, and \(\lambda(g\shprod t)=0\) by linearity. For \(t=1\) the result is \(\lambda(g)=0\). This proves vanishing on \(\J\), allowing all the multipliers in its definition. All four words in \eqref{eq:R} have the same image \(x^5yxy\), so
\begin{equation}\label{eq:lambda-value}
 \lambda(R)=(1-4\cdot64)\cdot4=-1020 .
\end{equation}
It remains to construct \(P\) and prove \eqref{eq:shuffle-zero}--\eqref{eq:coefficient}.

\subsection{The polynomial and the coefficient on the target word}

Work in the free associative algebra \(\Q\langle x,y\rangle\). Its basis is all words in \(x,y\), and multiplication is concatenation. Write \([f,g]=fg-gf\) for the commutator. A Lie polynomial is a linear combination of iterated commutators of \(x,y\), allowing the letters themselves. For a polynomial \(f\), let \(\partial_f\) be the derivation specified by
\[
 \partial_f(x)=0,\qquad \partial_f(y)=[y,f].
\]
That is, apply the Leibniz rule \(\partial_f(uv)=\partial_f(u)v+u\partial_f(v)\). On a word, this replaces one \(y\) at a time by \(yf-fy\) and sums the resulting expressions. The \emph{Ihara bracket} on Lie polynomials, with this convention, is \(\{f,g\}=[f,g]+\partial_f(g)-\partial_g(f)\) \cite[arXiv v1 \S1, eq.~(1.6)]{SalernoSchneps}.

The Ihara bracket lets us deduce the weight-eight stuffle identity from checks in weights three and five. Define the two input polynomials by
\begin{align}
 M&=[x,y], & U&=[x,M], & V&=[M,y], & A&=U+V, \notag\\
 B&=2[x,[x,U]]+4[x,[x,V]]-3[U,M]\notag\\
  &\qquad +4[x,[V,y]]+[M,V]+2[[V,y],y].\label{eq:polynomials}
\end{align}
We take
\begin{equation}\label{eq:P}
 P=\{B,A\}=[B,A]+\partial_B(A)-\partial_A(B).
\end{equation}
For Lie \(f\), the derivation \(\partial_f\) preserves the Lie algebra because
\(\partial_f([u,v])=[\partial_f(u),v]+[u,\partial_f(v)]\) and the two values on \(x,y\) lie in the Lie algebra. Thus \(P\) is a Lie polynomial. Every term in \eqref{eq:P} has length \(8\) and at least two copies of \(y\). In a concatenation the numbers of \(y\)'s add, and a derivation replaces one \(y\) by a word containing that \(y\) and a term of \(f\).

Only the one-\(y\) parts of \(A,B\) can contribute to \(\coeff{P}{x^5yxy}\). These parts are \(\operatorname{ad}_x^2 y\) and \(2\operatorname{ad}_x^4 y\), where \(\operatorname{ad}_x(f)=[x,f]\). In either term of the commutator \([B,A]\) the first factor contains a \(y\) within the first five positions. The target word first contains \(y\) in position six, so the commutator contributes zero.

In \(\partial_B(A)\), the \(yf\) part of the replacement \(y\mapsto yB-By\) still puts a \(y\) in the original position, at most three. For the \(-By\) part, the original one-\(y\) word must have no trailing \(x\), since the target word ends in \(y\). The only possible term is therefore \(-x^2By\). Its coefficient at the target is \(-\coeff{B}{x^3yx}=8\). The same examination in \(\partial_A(B)\) gives the only possible term \(-2x^4Ay\), with coefficient \(-2\coeff{A}{xyx}=4\). These coefficients follow from
\[
 \operatorname{ad}_x^k y=\sum_{i=0}^k(-1)^i\binom{k}{i}x^{k-i}yx^i .
\]
The three contributions in \eqref{eq:P} give \(0+8-4=4\), proving \eqref{eq:coefficient}.

\subsection{Why the shuffle and stuffle evaluations vanish}

We use two multiplicative maps to tensor products of concatenation algebras. For such a map \(\Delta\), called a \emph{coproduct} here, a polynomial \(f\) is \emph{primitive} if \(\Delta(f)=f\otimes1+1\otimes f\). The coefficient of \(u\otimes v\) of a primitive polynomial is zero whenever both words are nonempty. The commutator of two primitives is primitive. This follows by expanding \(\Delta([f,g])=[\Delta(f),\Delta(g)]\), since terms belonging to different factors commute.

First take the coproduct \(\Delta_{\shprod}\) that makes both letters primitive \cite[arXiv v1 \S1, eq.~(1.3) and following discussion]{SalernoSchneps}. It is defined by
\[
 \Delta_{\shprod}(x)=x\otimes1+1\otimes x,\qquad
 \Delta_{\shprod}(y)=y\otimes1+1\otimes y .
\]
In expanding \(\Delta_{\shprod}(w)\), each letter of \(w\) is assigned to one tensor factor. The coefficient of \(u\otimes v\) counts the interleavings that produce \(w\). Since \(P\) is a Lie polynomial in primitive letters, it is primitive. Its mixed tensor coefficients are therefore \(\coeff{P}{u\shprod v}=0\), proving \eqref{eq:shuffle-zero}.

For stuffle we need only words ending in \(y\). Let \(\pi_y(f)\) keep those terms of \(f\) and read each as a word of blocks \(y_j\). On the concatenation algebra of the blocks we use the one-color case of Racinet's stuffle coproduct \cite[\S2.3.1, p.~198]{Racinet}. It is defined by
\[
 \Delta_*(y_k)=\sum_{i=0}^k y_i\otimes y_{k-i},\qquad y_0=1 .
\]
Choosing \(i=0\) or \(i=k\) assigns the whole block to one side. Choosing \(0<i<k\) splits a block into a pair, whose merge is \(y_k\). Thus the coefficient of \(u\otimes v\) in \(\Delta_*(\pi_y(f))\) is \(\coeff{f}{u*v}\), by the three branches of \eqref{eq:stuffle-rec}. In particular \eqref{eq:stuffle-zero} follows if \(\pi_y(P)\) is primitive.

For a homogeneous polynomial \(f\) of degree \(m\), Racinet's theorem uses the \emph{corrected projection} \cite[\S3.3.1, p.~212]{Racinet}, \cite[arXiv v1 eq.~(1.4)]{SalernoSchneps},
\begin{equation}\label{eq:correction}
 f_*=\pi_y(f)+\frac{(-1)^{m-1}}{m}\coeff{f}{x^{m-1}y}\,y_1^m .
\end{equation}
In the two-letter case, the theorem states that Lie polynomials of degrees at least three with primitive corrected projections are closed under the Ihara bracket. Here primitivity of the corrected projection is for \(\Delta_*\), and the convention for the derivation is \(\partial_f(y)=[y,f]\). See Racinet's tangent Lie algebra and the two-letter statement of Salerno and Schneps \cite[\S3.3.1 and Proposition~4.A(i), pp.~212 and 215]{Racinet}, \cite[arXiv v1 \S1, eqs.~(1.3)--(1.6) and Racinet's theorem]{SalernoSchneps}.

We check the hypothesis on both inputs in \eqref{eq:P}. We use Racinet's primitive generators, defined as coefficients of a logarithm in the one-color case \cite[\S2.3.6 and Proposition~2.3.7, p.~200]{Racinet}. Define \(p_j\) for \(j\ge1\) by
\[
 \sum_{j\ge1}p_j t^j=\log\!\left(\sum_{k\ge0}y_k t^k\right).
\]
If \(Y(t)=\sum_{k\ge0}y_k t^k\), the rule for \(\Delta_*\) gives
\(\Delta_* Y(t)=(Y(t)\otimes1)(1\otimes Y(t))\).
The factors commute and have constant term \(1\), so the logarithm of their product is the sum of their logarithms. Each \(p_j\) is therefore primitive. The coefficients are given by the expansion of the formal logarithm,
\begin{equation}\label{eq:log-expansion}
 p_j=\sum_{\substack{1\le r\le j\\i_1+\cdots+i_r=j\\ i_1,\ldots,i_r\geq1}}
           \frac{(-1)^{r-1}}r\, y_{i_1}\cdots y_{i_r}.
\end{equation}
The corrected projections in the primitive generators \(p_j\) are
\begin{align}
 A_* &= p_3+\tfrac32[p_2,p_1], \label{eq:Aprime}\\
 B_* &= 2p_5+5[p_4,p_1]-10[p_3,p_2]+\tfrac56[[p_3,p_1],p_1]\notag\\
     &\qquad -\tfrac{25}6[p_2,[p_2,p_1]]+\tfrac52[[[p_2,p_1],p_1],p_1].
     \label{eq:Bprime}
\end{align}
For \eqref{eq:Aprime}, expanding \eqref{eq:polynomials} and applying \eqref{eq:correction} gives
\(y_3+y_2y_1-2y_1y_2+\tfrac13 y_1^3\). Substituting \eqref{eq:log-expansion} into the right-hand side gives the same four coefficients.

The table gives the coefficients of both sides of \eqref{eq:Bprime}. A list \(\mathbf i=(i_1,\ldots,i_r)\) denotes \(y_{i_1}\cdots y_{i_r}\). To check them in \(B_*\), take the coefficient of \(x^{i_1-1}y\cdots x^{i_r-1}y\) in \(B\) and add \(2/5\) for \(\mathbf i=(1,1,1,1,1)\). For the expression in the \(p_j\), use \eqref{eq:log-expansion} and concatenate the lists in each product.
\[
 \begin{array}{c@{\quad}r@{\qquad}c@{\quad}r}
 \mathbf i & \text{coefficient} & \mathbf i & \text{coefficient}\\
 (1,1,1,1,1)&2/5 &(2,1,1,1)&2\\
 (1,1,1,2)&-8 &(2,1,2)&9\\
 (1,1,2,1)&12 &(2,2,1)&-11\\
 (1,1,3)&-1 &(2,3)&9\\
 (1,2,1,1)&-8 &(3,1,1)&4\\
 (1,2,2)&4 &(3,2)&-11\\
 (1,3,1)&-1 &(4,1)&4\\
 (1,4)&-6 &(5)&2
 \end{array}
\]

All terms on the right of \eqref{eq:Aprime} and \eqref{eq:Bprime} are primitives or commutators of primitives. The bracket theorem gives that \(P_*\) is primitive. Every term of \(P\) contains at least two copies of \(y\), so \(\coeff{P}{x^7y}=0\) and \eqref{eq:correction} gives \(P_*=\pi_y(P)\). This proves \eqref{eq:stuffle-zero}. The construction now supplies all three identities needed for \eqref{eq:lambda-value} and completes the proof of Theorem~\ref{thm:main}. Appendix~\ref{sec:enumeration} gives an independent finite verification using integer word coefficients.

\section{Polynomial regularization and Zhao's preprint conjectures}\label{sec:zhao}

The single-letter comparisons in \eqref{eq:generators} use \(b=x_1\) once. Zhao's preprint formulations allow arbitrary leading runs of \(b\). A \emph{regularization} assigns a polynomial in \(T\) to such a word, treating \(T\) as the value of the divergent harmonic series. As in the level-one construction of Ihara, Kaneko and Zagier, there are two polynomial evaluations, one for each product \cite[Proposition~1 and Theorem~1, \S2]{IKZ2006}, \cite[Proposition~2.7, p.~4]{Zhao2007}, \cite[Proposition~2.8, p.~9]{Zhao2010}.

More precisely, let \(K\) be a commutative unital \(\Q\)-algebra, and let \(f:H^0\to K\) be unital, linear and multiplicative for both products. By Lemma~\ref{lem:contraction}, there are unique multiplicative extensions \(f^{\shprod}, f^*:H^1\to K[T]\) for shuffle and stuffle, respectively, with \(b\) taking the value \(T\). The expected relation between the two is
\begin{equation}\label{eq:zhao-regularization}
 f^{\shprod}=\rho_f\circ f^*,\qquad
 \rho_f(e^{Tu})
 =\exp\!\left(\sum_{n\geq2}\frac{(-1)^n}{n}
                    f(x_0^{n-1}b)u^n\right)e^{Tu}.
\end{equation}
The equality on the right is a formal power series in \(u\). Comparing coefficients of \(u^j/j!\) defines the \(K\)-linear map \(\rho_f\) on every \(T^j\). Zhao's 2007 letters \(a,b,c\) and his 2008 letters \(a,b_0,b_1\) at level two are \(x_0,x_1,x_{-1}\), with the cumulative signs of \eqref{eq:encoding} \cite[\S2, pp.~2--4, especially the converting rule and eq.~(5)]{Zhao2007}, \cite[eqs.~(2.1)--(2.5), pp.~3--5]{Zhao2008}. Equation~\eqref{eq:zhao-regularization} is condition~(i) of the stated regularization comparisons \cite[Conjecture~2.8(i), p.~5]{Zhao2007}, \cite[Theorem~3.1(i), p.~6]{Zhao2008}. For the numerical evaluation \(Z\), one has \(Z(x_0^{n-1}b)=\zeta(n)=\sum_{m\ge1} m^{-n}\), and Zhao's regularization theorem gives \eqref{eq:zhao-regularization} \cite[Theorem~2.9, p.~6]{Zhao2008}, \cite[Theorem~2.9, p.~9]{Zhao2010}.

\begin{lemma}\label{lem:dual-regularization}
Let \(\ell:H^1\to\Q\) be linear and vanish on all depth-one words and on both products of any two nonempty words in \(H^1\). Let \(K=\Q[\delta]/(\delta^2)\) be the algebra of dual numbers. Set \(\chi(1)=1\) and \(\chi(w)=\delta\ell(w)\) for nonempty words. Then \(f=\chi|_{H^0}\) is multiplicative for both products and satisfies \eqref{eq:zhao-regularization}.
\end{lemma}

\begin{proof}
The element \(\delta\) is nonzero and satisfies \(\delta^2=0\). For a product of two nonempty words, \(\chi\) vanishes on the product by hypothesis and the product of the two \(\chi\)-values vanishes by \(\delta^2=0\). This gives multiplicativity for both products, including the unit. By the depth-one hypothesis \(\chi(b)=0\) and \(f(x_0^{n-1}b)=0\) for every \(n\ge2\), giving \(\rho_f=\mathrm{id}\).

We construct a common polynomial extension. Let \(L:H^1\to H^1\) delete an initial \(b\), with value zero on \(1\) and on words whose first letter differs from \(b\). For shuffle, \eqref{eq:shuffle-rec} shows that an initial \(b\) in the result comes from the first letter of one of the two inputs. Removing it gives the corresponding product with that letter deleted. For stuffle, no merge can produce the exponent-one positive pair. If that pair occurs first, it must come from the first entry of one input. Its sign \(1\) leaves the cumulative signs of the remaining entries unchanged. So the argument with \eqref{eq:stuffle-rec} gives the same deletion rule. In each case the two choices retain their multiplicities, even when both heads are \(b\). Thus for either product \(\diamond\) one has
\[
 L(u\diamond v)=(Lu)\diamond v+u\diamond(Lv).
\]

Set
\[
 \mathcal E(w)=\sum_{j\geq0}\chi(L^jw)\frac{T^j}{j!}.
\]
This is a polynomial because deletion lowers the length. Iterating the derivation identity gives
\[
 L^j(u\diamond v)=\sum_{i=0}^j\binom ji (L^iu)\diamond(L^{j-i}v).
\]
Applying \(\chi\) and using multiplicativity proves \(\mathcal E(u\diamond v)=\mathcal E(u)\mathcal E(v)\) by comparing the coefficients of \(T^j\). On \(H^0\), \(L=0\), so \(\mathcal E=f\). Also \(L(b)=1\) and \(\chi(b)=0\), giving \(\mathcal E(b)=T\). The uniqueness of the two polynomial extensions now gives \(f^{\shprod}=\mathcal E=f^*\). This proves \eqref{eq:zhao-regularization} for \(f\).
\end{proof}

The \emph{universal algebra} for a set of relations has a canonical value for each admissible word. Every map satisfying the relations factors through it by an algebra homomorphism. In particular, the numerical map \(Z\) factors through it. Zhao writes \(R_{\mathrm{EDS}}\) for the universal algebra in the 2007 preprint and \(R_{\mathrm{RDS}}\) in the 2008 preprint. Main Conjecture~1 of the 2007 preprint and the level-two clause of Conjecture~7.1 of the 2008 preprint assert that the numerical maps for \eqref{eq:zhao-regularization} are injective \cite[p.~5]{Zhao2007}, \cite[p.~14]{Zhao2008}.

\begin{corollary}\label{cor:zhao}
The class of \(R\) in \eqref{eq:R} is nonzero in Zhao's universal algebras for extended double shuffle in the 2007 preprint and regularized double shuffle at level two in the 2008 preprint. Its numerical value is zero. Hence the stated level-two injectivity assertions fail in the two preprints.
\end{corollary}

\begin{proof}
Apply Lemma~\ref{lem:dual-regularization} to the functional \(\lambda\) of Theorem~\ref{thm:main}. The product vanishings follow from \eqref{eq:shuffle-zero} and \eqref{eq:stuffle-zero} by erasing signs. Every term of \(P\) contains at least two copies of \(y\), so \(\lambda\) vanishes on depth-one words. The resulting map \(f\) factors through each universal algebra in the statement and takes the nonzero value \(-1020\delta\) on \(R\). The numerical map takes \(R\) to zero by Theorem~\ref{thm:main}.
\end{proof}

\section{The weight-eleven counterexample to Zhao's published conjecture}\label{sec:zhao-published}

Let \(Z_{\mathrm{SR}}:H^0\to R_{\mathrm{SR}}\) be the canonical map to the universal algebra for the four families of standard relations in Zhao's journal article. Its numerical specialization \(\varphi_{\mathbb C}:R_{\mathrm{SR}}\to\mathbb C\) satisfies \(Z=\varphi_{\mathbb C}\circ Z_{\mathrm{SR}}\). The level-two clause of Conjecture~6.1 asserts that \(\varphi_{\mathbb C}\) is injective \cite[Definition~5.1, diagram~(20) and Conjecture~6.1, pp.~15--17]{Zhao2010}. The regularized distribution relations include convergent finite distribution, so \(Z_{\mathrm{SR}}(R)=0\) for the weight-eight difference \(R\) of \eqref{eq:R} \cite[eqs.~(14) and (18), pp.~10--13]{Zhao2010}.

\begin{theorem}\label{thm:zhao-published}
In the integral alphabet write \(a=x_0\), \(b=x_1\), \(c=x_{-1}\), and \(d=b-c\). Set
\begin{equation}\label{eq:duality-words}
 u=acac^7d,\qquad v=ac^7dcd .
\end{equation}
Then \(Z(u)=Z(v)\) and \(Z_{\mathrm{SR}}(u)\ne Z_{\mathrm{SR}}(v)\). Thus \(\varphi_{\mathbb C}\) has a nonzero kernel, disproving the level-two clause of Zhao's published Conjecture~6.1.
\end{theorem}

\subsection{The six-term identity}

For a list of nonzero integers write \(Z(k_1,\ldots,k_r)\) for the sum in \eqref{eq:z-def} with exponents \(|k_j|\) and signs \(\operatorname{sgn}(k_j)\). Let \(\one_6\) denote six consecutive positive ones. In this notation the identity is
\begin{equation}\label{eq:six-term}
 -\sum_{t=\pm1} t\,Z(-2,2,\one_6,t)
 =\sum_{s,t=\pm1} st\,Z(-2,\one_6,s,s,t).
\end{equation}
For \(u\), the choice of final color \(\eta=\pm1\) in \(d\) has coefficient \(\eta\) and final series sign \(t=-\eta\). For \(v\), the two choices of color \(\eta,\theta\) in the two copies of \(d\) have coefficient \(\eta\theta\) and give the final three series signs \(-\eta,-\eta,-\theta\). This gives \eqref{eq:six-term} by \eqref{eq:encoding}. Every expanded word starts with \(ac\) and ends in a sign letter. Its absolute series converges, since the first exponent is \(2\) and the remaining nested sum at outer index \(m\) is bounded by \((1+\log m)^9\).

Write \(\omega_a,\omega_b,\omega_c\) for the forms \(dt/t,dt/(1-t),-dt/(1+t)\) of Section~\ref{sec:setup}, and \(\omega_d=\omega_b-\omega_c=2\,dt/(1-t^2)\). The involution \(\phi(t)=(1-t)/(1+t)\) reverses the endpoints. Direct substitution gives
\[
 -\phi^*\omega_a=\omega_d,\qquad
 -\phi^*\omega_d=\omega_a,\qquad
 -\phi^*\omega_c=\omega_c .
\]
In the simplex of decreasing integration variables, substitute \(t_j=\phi(s_{12-j})\) for \(1\le j\le11\). The new variables are again decreasing. The negative pullbacks account for reorienting each variable from \(0\) to \(1\). This reverses the word and interchanges \(a,d\), leaving \(c\) fixed. The resulting word from \(u\) is \(v\). The substitution is the level-two duality transformation \cite[\S5.3]{BroadhurstDuality}, \cite[Theorem~1.1 and \S3.1, specialization at \(z=-1\)]{HiroseIwakiSatoTasaka}.

\subsection{A model of the standard relations}

Define two concatenation homomorphisms from the alphabet \(a,b,c\) to the binary alphabet \(x,y\) of Section~\ref{sec:main} by their values on the three letters:
\[
 \begin{array}{c|ccc}
     &a&b&c\\ \hline
   p &2x&y&y\\
   i &x&y&0
 \end{array}
\]
These are Zhao's power and inclusion maps for the divisor \(2\) of the level \cite[\S4, pp.~12--13]{Zhao2010}. To prove separation we will construct an integer polynomial \(F\) of weight eleven such that
\begin{align}
 \coeff{F}{r\shprod s}&=0 &&(r,s\text{ nonempty words in }H),\notag\\
 \coeff{F}{r*s}&=0 &&(r,s\text{ nonempty words in }H^1),\notag\\
 \coeff{F}{a^{10}b}&=\coeff{F}{a^{10}c}=0,\qquad p(F)=i(F),\label{eq:zhao-criteria}\\
 \coeff{F}{u}&=57316,\qquad \coeff{F}{v}=0.\notag
\end{align}
Here \(\coeff{F}{w}\) means the coefficient of \(w\) in \(F\), extended linearly in \(w\).

To see why these conditions suffice, apply Lemma~\ref{lem:dual-regularization} with \(\ell(w)=\coeff{F}{w}\). The map \(f:H^0\to\Q[\delta]/(\delta^2)\) so obtained satisfies the regularized double shuffle relations. The same coefficient rule for \(\chi\) defines a shuffle homomorphism on \(H\), since \(\chi\) vanishes on all shuffles of two nonempty words and its values on those words lie in \(\Q\delta\). It takes both \(a\) and \(b\) to zero by homogeneity. The triangular basis in the proof of Lemma~\ref{lem:contraction} shows that these two values and the values on \(H^0\) uniquely determine a shuffle homomorphism on \(H\).

Zhao's normalized shuffle series \(I_f\) has the coefficients of this homomorphism. Indeed the normalization gives constant term \(1\), zero on \(a,b\), and shuffle multiplication of coefficients. Proposition~4.3 expresses its remaining coefficients in terms of admissible ones \cite[Proposition~4.3, pp.~11--12]{Zhao2010}. It follows that \(I_f=1+\delta F\). For the divisor \(2\), the regularized distribution identity is the specialization of Zhao's equation~(18) \cite[Proposition~4.5, p.~13]{Zhao2010}:
\[
 p(I_f)=\exp(f(c)y)\,i(I_f).
\]
Here \(f(c)=0\) and \(p(F)=i(F)\), so the identity holds as a series, including words beginning in \(y\) or ending in \(x\). The divisor \(1\) gives the identity map on both sides. The admissible weight-one space has the single value \(Z(c)=-\log 2\ne0\), hence there is no nonzero rational weight-one relation. Finally, \(f\) respects the lifted relations since multiplying a satisfied relation by a lower-weight value preserves the equality, and \(f\) respects each product used to expand it \cite[\S\S5--6, pp.~14--16]{Zhao2010}. By the universal property in diagram~(20), \(f\) factors through \(Z_{\mathrm{SR}}\). Its value on \(u-v\) is \(57316\delta\ne0\), which proves the desired separation once \eqref{eq:zhao-criteria} is established.

\subsection{Two Ihara brackets}

Let \(\tau\) fix \(a\) and interchange \(b,c\). The level-two Ihara bracket is
\[
 \{S,T\}=[S,T]+\partial_S(T)-\partial_T(S),\qquad
 \partial_S(a)=0,\quad\partial_S(b)=[b,S],\quad
 \partial_S(c)=[c,\tau S].
\]
As in the binary case, \(\partial_S\) is a concatenation derivation. The interchange \(\tau\) is the action of the negative sign on the two nonzero colors \cite[eqs.~(3.1.10.2), (3.1.12.1)--(3.1.12.2), p.~210]{Racinet}. For a binary polynomial \(Q\), write \(\widetilde Q=Q(a,b+c)\) for the substitution as a concatenation homomorphism. Use the polynomials \(A,P\) of \eqref{eq:polynomials} and \eqref{eq:P}. Define
\begin{align}
 G={}&8[a,[a,b]]+8[[a,b],b]-6[a,[a,c]]+[[a,c],c]\notag\\
    &-13[a,[c,b]]-5[[a,b],c]+[c,[c,b]]-7[[c,b],b],\label{eq:zhao-cubic}\\
 M_{11}={}&\{\widetilde P,G\},\qquad C_{11}=\{P,A\},\qquad
 F=2047M_{11}-2040\widetilde C_{11}.\label{eq:zhao-F}
\end{align}
The first bracket uses the three-letter alphabet and the second uses the two-letter alphabet. We first show that each contributes zero to the required products.

The corrected projection at level two is the signed version of \eqref{eq:correction}. Given a homogeneous \(S\) of degree \(n\), keep its words ending in \(b\) or \(c\) and decode their successive signs by \eqref{eq:encoding}. Denote the resulting polynomial in blocks \(y_{j,\epsilon}\) by \(\mathbf q\pi_Y(S)\), where \(y_{j,\epsilon}\) stands for the index pair \((j,\epsilon)\). Add the correction
\begin{equation}\label{eq:zhao-correction}
 S_*=\mathbf q\pi_Y(S)+
     \frac{(-1)^{n-1}}n\coeff{S}{a^{n-1}b}\,y_{1,+}^n .
\end{equation}
The harmonic coproduct sends a block to its two assignments to one side and all splittings into two nonempty blocks whose weights add and whose signs multiply to the original sign. Extended multiplicatively for concatenation, its coefficient on a pair of words is the pairing with their stuffle product, by \eqref{eq:stuffle-rec}. Thus \(S_*\) is primitive precisely when it vanishes on all stuffles of nonempty block words. At levels one and two, a homogeneous Lie polynomial of degree at least three with primitive \(S_*\) belongs to Racinet's Lie algebra \(\mathfrak{dmr}_0\). The extra low-degree coefficient conditions are automatic in these degrees. Racinet proves that this space is closed under the corresponding Ihara bracket \cite[\S\S3.3.1 and 3.3.8 and Proposition~4.A(i), pp.~212 and 215]{Racinet}. Lie polynomials also annihilate shuffles, by the primitive-letter coproduct of Section~\ref{sec:main}, now with all three letters primitive.

The calculation of Section~\ref{sec:main} gives \(P,A\in\mathfrak{dmr}_0\) in the binary alphabet. Substitution preserves Lie polynomials, and a coefficient of \(\widetilde Q\) is the coefficient of \(Q\) at the word with its signs erased. Erasing signs commutes with the stuffle recursion, including on divergent words, because forgetting the signs before or after a merge has the same result. Every term of \(P\) has depth at least two, so the correction for \(\widetilde P\) is zero. Its stuffle pairings therefore all vanish, and \(\widetilde P\) belongs to the level-two \(\mathfrak{dmr}_0\).

For \(G\), the correction in \eqref{eq:zhao-correction} is \(\frac83 y_{1,+}^3\). All pairings of \(\mathbf q\pi_Y(G)\) with stuffle products of total weight three are covered, up to exchanging inputs, by the following table in signed index notation:
\[
\begin{array}{c|rrrrrr}
 * &(2)&(-2)&(1,1)&(1,-1)&(-1,1)&(-1,-1)\\ \hline
 (1)  &0&0&-8&0&0&0\\
 (-1) &0&0& 0&0&0&0
\end{array}
\]
For verification, let \(g(k_1,\ldots,k_r)\) be the coefficient of the word for these signed indices in \(G\). For \(r,s,t=\pm1\) the entries for \((r)*(2s)\) and \((r)*(s,t)\) are, respectively,
\[
\begin{split}
 &g(r,2s)+g(2s,r)+g(3rs),\\
 &g(r,s,t)+g(s,r,t)+g(s,t,r)+g(2rs,t)+g(s,2rt).
\end{split}
\]
Substituting \eqref{eq:zhao-cubic} gives the entries shown. For example, \((1)*(1,1)\) gives \(3\cdot0+8-16=-8\), while \((-1)*(-1,1)\) gives \(2(-7)+1+8+5=0\). The first of these is the only product in the table containing \(y_{1,+}^3\), with multiplicity three. The correction contributes \(8\) in this entry, proving \(G_*\) primitive. Thus \(G\in\mathfrak{dmr}_0\).

Closure now applies to both brackets in \eqref{eq:zhao-F}. Depth adds under each term of an Ihara bracket, since a derivation replaces a sign letter by a word containing that letter and a term of the other input. Both brackets have minimum depth at least three, and their corrections vanish. The same sign erasure argument applied to \(C_{11}\) gives the vanishing for the substitution \(\widetilde C_{11}\). This proves the product and depth-one conditions on \(F\) in \eqref{eq:zhao-criteria}.

\subsection{Cancellation of the distribution difference}

The maps \(p,i\) preserve the Ihara brackets. For \(p\), one has \(p\tau=p\), so application to \(\partial_S(b)\) or \(\partial_S(c)\) gives \([y,p(S)]\). For \(i\), application to \(\partial_S(c)\) gives zero and application to \(\partial_S(b)\) gives \([y,i(S)]\). Both derivations kill the zero letter and its image. The rules on letters extend by the Leibniz rule.

In the cubic, \(i(G)=8A\), as only the first two commutators survive. For \(p(G)\), terms containing two \(a\)'s contribute \(4(8-6)[x,[x,y]]\), and those containing one \(a\) contribute \(2(8+1-5)[[x,y],y]\). The terms with \([c,b]\) vanish. Therefore \(p(G)=i(G)=8A\). For a homogeneous binary \(Q\) of degree \(n\),
\[
 p(\widetilde Q)=2^n Q,\qquad i(\widetilde Q)=Q .
\]
Using the homomorphism property for brackets gives
\[
 (p-i)M_{11}=8(2^8-1)C_{11}=2040C_{11},\qquad
 (p-i)\widetilde C_{11}=(2^{11}-1)C_{11}=2047C_{11}.
\]
The two contributions cancel in \eqref{eq:zhao-F}, giving \(p(F)=i(F)\).

\subsection{The separating coefficient}

The number of zero letters adds under each term of a bracket, because a sign letter is replaced by a word with all the zeros of the inserted term. Every term of \(A,B\) contains at least one \(x\), so \(P\) has at least two and \(C_{11}\) at least three. Neither \(u\) nor \(v\) has three \(a\)'s, and \(v\) has only one. Hence \(\widetilde C_{11}\) contributes to neither word and \(M_{11}\) contributes nothing to \(v\).

The coefficient needed for \(u\) is
\begin{equation}\label{eq:xyxy}
 \coeff{P}{xyxy^5}=4.
\end{equation}
Only the one-\(x\) parts of \(A,B\) can contribute. Set \(E_0=x\) and \(E_{j+1}=[E_j,y]\). In \eqref{eq:polynomials} the one-\(x\) parts are \(E_2\) and \(2E_4\), respectively. The commutator term of \(P\) contributes zero, since the first three letters of the target already contain two \(x\)'s. In \(\partial_{E_j}(E_k)\) for \((j,k)=(4,2),(2,4)\), a term of \(E_k\) starting with \(y\) can yield a word starting with \(x\) only by differentiating that leading \(y\). This puts a block \([y,E_j]\) with just one \(x\) in the first \(j+2\) positions. Thus only the term \(xy^k\) of \(E_k\) can contribute. In it the first \(y\) can be replaced by a block beginning \(yx\), with coefficient \(1+j\) from \([y,E_j]=yE_j-E_jy\). The second \(y\) can be replaced by a block beginning \(x\), with coefficient \(-1\). These coefficients follow from \(\coeff{E_j}{xy^j}=1\) and \(\coeff{E_j}{yxy^{j-1}}=-j\) in the binomial expansion of \(E_j\). Differentiating any later \(y\) leaves the third letter equal to \(y\). This gives \(2(4-2)=4\) in \eqref{eq:xyxy}.

In \(M_{11}\) only the part \(G_0=[c,[c,b]]-7[[c,b],b]\) of \(G\) without \(a\) can contribute to \(u\). Since \(\tau\widetilde P=\widetilde P\), on the subalgebra in \(b,c\) the derivation \(\partial_{\widetilde P}\) equals \(T\mapsto[T,\widetilde P]\), by agreement on the generators. This cancels \([\widetilde P,G_0]\) with \(\partial_{\widetilde P}(G_0)\), leaving the coefficient in \(-\partial_{G_0}(\widetilde P)\).

Each differentiation replaces one \(b+c\) in \(P(a,b+c)\) by
\[
 D_0=[b,G_0]+[c,\tau G_0],\qquad
 \coeff{D_0}{c^4}=0,\qquad
 \coeff{D_0}{c^3b}=\coeff{G_0}{b^2c}=-7 .
\]
The first coefficient vanishes because \(G_0\) has no pure cube. For the second, only \(c\,\tau G_0\) can contribute. In the summand \(acac^7c\) of \(u\), every interval of four consecutive letters avoiding \(a\) consists solely of \(c\)'s. Its coefficient is therefore zero. In \(acac^7b\), the only such interval containing \(b\) consists of the last four letters. Collapsing those four letters to a single \(y\) and erasing the other colors gives \(xyxy^5\). By \eqref{eq:xyxy},
\[
 \coeff{M_{11}}{u}=-4(-7)=28,\qquad
 \coeff{F}{u}=2047\cdot28=57316 .
\]
This proves the last line of \eqref{eq:zhao-criteria} and completes the proof of Theorem~\ref{thm:zhao-published}. Appendix~\ref{sec:enumeration} gives an independent integer check of \eqref{eq:zhao-criteria}.

\section{The finite comparison with the shuffles used by BBV}\label{sec:comparison}

The functional proves nonmembership in the full ideal. We now explain how much of the full system is already present in the computation using fewer shuffles. The objects in this section are formal quotients of word algebras. A dimension here counts formal classes modulo the stated equations.

\subsection{Two polynomial presentations}

Introduce a commuting variable \(T_w\) for each nonempty admissible word \(w\), with weight the length of \(w\). For a linear combination of nonempty admissible words, \(T\) means the same linear combination of the corresponding variables. Let \(C\) be the quotient of the polynomial algebra by the equations
\begin{align}
 T_u T_v &= T_{u*v} &&\text{for all admissible }u,v,\label{eq:c-stuffle}\\
 T_u T_v &= T_{u\shprod v} &&\text{for admissible }u,v
                                 \text{ with a depth-one factor},\label{eq:c-shuffle}\\
 0&=T_{D(v)} &&\text{for all admissible }v.\label{eq:c-mixed}
\end{align}
Let \(C_{\rm all}\) impose the second equation for every admissible pair. All the equations are homogeneous for the weights of the variables. By Lemma~\ref{lem:contraction} the full admissible quotient is
\[
 \mathcal Q=H^0/(\J\cap H^0)=H^0/\J_0.
\]
There are natural graded homomorphisms \(C\longrightarrow C_{\rm all}\longrightarrow\mathcal Q\), where \(T_w\) maps to the class of \(w\). The last arrow is an isomorphism: the inverse maps a word \(w\) to \(T_w\) and \(1\) to the unit, extending linearly. The full shuffle equations make the inverse multiplicative. Equations \eqref{eq:c-stuffle}--\eqref{eq:c-mixed}, with all shuffles, kill the generators of \(\J_0\). In particular \(C\longrightarrow \mathcal Q\) is surjective.

\begin{theorem}\label{thm:comparison}
The surjection \(C\longrightarrow\mathcal Q\) is an isomorphism in weights \(1\) through \(8\). The dimensions in these weights are \(1,2,3,5,8,13,21,35\), respectively.
The subspace in weight eight spanned by products of strictly positive weights has dimension \(29\).
The classes of the finite distribution differences \eqref{eq:differences} vanish in weights below eight and span the line generated by the class of \(R\) in weight eight. Imposing \(R=0\) gives dimension \(34\) in weight eight, and dimension \(5\) after also passing to the quotient by the subspace of products.
\end{theorem}

\subsection{The computation in weight two}

This example illustrates how the polynomial equations are used. In this section, a negative entry \(-j\) in an index list denotes the pair \((j,-1)\), and a positive entry \(j\) denotes \((j,1)\). We use the index list as the subscript of the corresponding \(T_w\). Weight one has just one variable \(G=T_{(-1)}\). At weight two, the spanning columns are the four words with series indices \((2),(-2),(-1,1),(-1,-1)\), together with \(G^2\). The three equations are
\[
 \begin{aligned}
 2T_{(-1,-1)}+T_{(2)}-G^2&=0&&\text{(stuffle)},\\
 2T_{(-1,1)}-G^2&=0&&\text{(shuffle)},\\
 T_{(-1,1)}+T_{(-2)}-T_{(-1,-1)}&=0&&\text{(mixed comparison)}.
 \end{aligned}
\]
The two products here are those of \(x_{-1}\) with itself. For the mixed equation, stuffling \(b\) with \(x_{-1}\) adds the three lists \((1,-1),(-1,1),(-2)\), and shuffling gives the lists \((1,-1),(-1,-1)\). After cancellation the displayed equation remains. Elimination expresses every weight-two symbol in terms of \(T_{(2)}\) and \(G^2\), with no relation on those two. The three rows have independent leading columns and exhaust the defining equations of weight two, and there are no lower-weight equations. This also gives \(T_{(-2)}=-T_{(2)}/2\), which makes the weight-two distribution difference vanish.

\subsection{How the matrices give the two bounds}

Use the symbols in Table~\ref{tab:variables} as polynomial variables, with weights equal to the sums of the absolute indices in their labels. The calculation proceeds in increasing weight. The starting map in weight one is \(T_{(-1)}\mapsto T_{(-1)}\). Inductively the monomials of each weight less than \(n\) in the selected variables of those weights form a basis of the corresponding pieces of \(C\) and \(C_{\rm all}\), and \(q_w\) denotes the polynomial expression already computed for \(T_w\) in that basis.

\begin{table}[htbp]
\centering
\begin{tabular}{cl}
\toprule
Weight & Signed index lists of the selected variables\\
\midrule
1 & \((-1)\)\\
2 & \((2)\)\\
3 & \((-3)\)\\
4 & \((-3,1)\)\\
5 & \((-5),\ (-3,1,1)\)\\
6 & \((-5,1),\ (-3,1,1,1)\)\\
7 & \((-7),\ (-5,1,1),\ (-3,3,1),\ (-3,1,1,1,1)\)\\
8 & \((-7,1),\ (-5,3),\ (-5,1,1,1),\ (-3,3,1,1),\
      (-3,1,1,1,1,1),\ (6,2)\)\\
\bottomrule
\end{tabular}
\caption{The symbols used as polynomial coordinates.}\label{tab:variables}
\end{table}

At weight \(n\), the matrix has one column for each admissible word of weight \(n\), and one for each monomial of weight \(n\) in the lower-weight variables. For \(n\ge2\) there are \(4\cdot3^{n-2}\) word columns, from two choices each for the first and last letters and three choices at each interior position. The columns span the degree-\(n\) piece \(C_n\). Indeed, a product of two or more word variables of total weight \(n\) has factors of smaller weights, so it can be expressed using the known polynomials \(q_w\).

For every unordered admissible pair \(u,v\) of total weight \(n\), with repetition allowed, insert a row for \(T_{u*v}-q_u q_v\). If at least one of \(u,v\) has depth one, insert the analogous row for shuffle. For each admissible \(v\) of weight \(n-1\), insert the word row for \(D(v)\), with zero product columns. In a product row, the first part lists the coefficients of the output words and the second part is the coefficient vector of \(-q_u q_v\) in the lower-variable monomials. The recursions \eqref{eq:shuffle-rec} and \eqref{eq:stuffle-rec} give every word coefficient. The product columns can also be enumerated as the union of the supports of the \(q_u q_v\). In fact every lower-variable monomial splits into one selected variable and a complementary monomial. The lower-weight word images span the complementary weight, since every product in \(C\) can be expanded as a linear combination of words using \eqref{eq:c-stuffle}. Thus the monomial appears in some product support.

Let \(N\) be the number of columns. Every row is a relation on the spanning columns of \(C_n\). We reduce the matrix modulo the Mersenne primes \(2^{61}-1\) and \(2^{31}-1\) \cite[entries 8 and 9]{MersennePrimes}. Over both fields the ranks are equal to the number \(r\) in Table~\ref{tab:ranks}. Rational denominators are invertible in both fields. A nonzero \(r\)-row, \(r\)-column minor after reduction is the reduction of a nonzero rational minor. Hence the rank over \(\Q\) is at least \(r\), and
\begin{equation}\label{eq:upper-dim}
 \dim_{\Q} C_n\le N-r .
\end{equation}

\begin{table}[htbp]
\centering
\setlength{\tabcolsep}{5pt}
\begin{tabular}{crrrrrrrr}
\toprule
 & \multicolumn{2}{c}{Columns} & \multicolumn{3}{c}{Equation rows}
 & \multicolumn{1}{c}{Modular} & & \multicolumn{1}{c}{Distribution}\\
\cmidrule(lr){2-3}\cmidrule(lr){4-6}
 \(n\) & Word & Product & Stuffle & Shuffle & Mixed & rank \(r\) & \(N-r\) & rank\\
\midrule
2 & 4    & 1  & 1    & 1    & 1   & 3    & 2  & 0\\
3 & 12   & 2  & 4    & 4    & 4   & 11   & 3  & 0\\
4 & 36   & 4  & 22   & 19   & 12  & 35   & 5  & 0\\
5 & 108  & 6  & 84   & 64   & 36  & 106  & 8  & 0\\
6 & 324  & 11 & 330  & 207  & 108 & 322  & 13 & 0\\
7 & 972  & 17 & 1188 & 636  & 324 & 968  & 21 & 0\\
8 & 2916 & 29 & 4230 & 1931 & 972 & 2910 & 35 & 1\\
\bottomrule
\end{tabular}
\caption{The restricted system in each weight and the rational ranks of the finite distribution images.}\label{tab:ranks}
\end{table}

A matching lower bound requires a model of \emph{all} the equations, including the shuffles omitted from the matrix. The following steps produce and check that model. Appendix~\ref{sec:reproduce} gives additional arithmetic details.

\begin{enumerate}
\item Choose the free coordinates to be the selected weight-\(n\) word variables and all product columns. In each modular matrix, row reduction gives \(N-r\) free coordinates. Restriction from the nullspace to the chosen coordinates is a bijection, as checked by elimination. Normalize its basis so that each nullspace vector has one chosen coordinate equal to \(1\) and the other chosen coordinates equal to \(0\). The values of a word in these vectors are the residues of its proposed polynomial coefficients.

\item Lift each pair of modular residues to a rational candidate. Combine the two residues by the Chinese remainder theorem, then use Euclidean division to find a fraction with the combined residue. This step only proposes the coefficients of \(q_w\). The next step checks them as rational numbers.

\item In weight \(n\), check each selected word has itself as image, and check the polynomial identities
\[
   q_{u*v}=q_u q_v=q_{u\shprod v}
   \quad\text{for every admissible pair }u,v,\qquad
   q_{D(v)}=0 .
\]
Here \(q\) on a linear combination means the sum of the images with the word coefficients. Use one common denominator for all proposed word images and all lower-weight products \(q_u q_v\) in weight \(n\). Multiplying both sides by this denominator gives coefficientwise integer tests. The computation checks every one of these equalities in every weight \(2\le n\le8\). In weight eight this includes all \(4{,}230\) finite shuffle equations, of which \(2{,}299=4{,}230-1{,}931\) were omitted in forming the matrix.
\end{enumerate}

Let \(\mathcal P_{\le n}\) be the polynomial algebra in the selected variables up to weight \(n\), with every component of weight greater than \(n\) set to zero. The assignment of \(T_w\) to its verified polynomial in weight at most \(n\), and to zero in higher weights, defines a homomorphism \(C_{\rm all}\to\mathcal P_{\le n}\). In weights up to \(n\) the displayed tests and the induction hypothesis give all the defining equations. Above weight \(n\) the target is zero. This also kills all polynomial multiples of the equations, since the map is multiplicative.

The \(N-r\) selected coordinates consist of the new word variables and the weight-\(n\) monomials in lower variables. These elements of \(C_{\rm all}\) map to distinct monomials of \(\mathcal P_{\le n}\), so they are linearly independent in \(C_{\rm all}\). Therefore \(\dim_{\Q}(C_{\rm all})_n\ge N-r\). Together with the surjection from \(C\) and \eqref{eq:upper-dim}, this proves equality, the claimed isomorphism, and the basis used at the next step.

\subsection{The effect of imposing finite distribution}

For the last column of Table~\ref{tab:ranks}, form the vector \(q_{R_{\mathbf s}}\) of coefficients in the computed monomial basis, for each positive composition \(\mathbf s\) of \(n\) with first part at least two. Subtracting one from its first part gives an arbitrary positive composition of \(n-1\), so there are \(2^{n-2}\) rows in weight \(n\ge2\). Clearing denominators and taking their rank over \(\Q\) gives zero for \(2\le n\le7\) and one for \(n=8\). The weight-one family is empty. The functional from Theorem~\ref{thm:main} shows that \(R=R_{(6,2)}\) spans the line in weight eight.

The weight-eight product subspace has the \(29\) lower-variable monomials as a basis. Each such monomial is a product of positive weights, and every such product is a combination of these monomials. As a shuffle functional, \(\lambda\) kills this whole subspace and is nonzero on \(R\). Since \(R\) is homogeneous of weight eight, its ideal adds just its own line in weight eight, and this line meets the product subspace only at zero. Thus the dimension becomes \(35-1=34\), and the quotient by the image of the product subspace has dimension \(34-29=5\). This completes the proof of Theorem~\ref{thm:comparison}.

\appendix

\section{Evaluation of the finite and mixed comparisons}\label{sec:evaluation}

For any word of \(H^1\), let \(Z_N(w)\) be the sum in \eqref{eq:z-def} with \(n_1\le N\), with \(Z_N(1)=1\). For \(0<t<1\), let \(I_t(w)\) be the corresponding iterated integral with upper endpoint \(t\), and let \(I_t(1)=1\). The relation between the two forms is
\begin{equation}\label{eq:abel}
 I_t(w)=\sum_{n_1>\cdots>n_d>0}
     t^{n_1}\frac{\epsilon_1^{n_1}\cdots\epsilon_d^{n_d}}
             {n_1^{s_1}\cdots n_d^{s_d}}
 = (1-t)\sum_{N\ge0} t^N Z_N(w)
\end{equation}
for nonempty words. For the first equality, differentiate the series on \(0<t<1\), where it converges absolutely and locally uniformly with its derivative. A leading \(x_0\) gives \(1/t\) times the series for the word with \(x_0\) removed, by lowering \(s_1\) by one. For a leading \(x_{\epsilon_1}\), the derivative has \(s_1=1\), and summing the geometric series over \(n_1>n_2\) gives the factor \(\epsilon_1/(1-\epsilon_1 t)\). The first remaining series sign is then \(\epsilon_1\epsilon_2\), in agreement with removing the first cumulative sign letter. For depth one the remaining series is \(1\). These are the differential recursions of the iterated integrals, and both expressions vanish at \(t=0\) for nonempty words. The second equality follows by summing \(t^N\) for \(N\ge n_1\).

Here are the tail estimates used to pass to the endpoint. For a signed list of depth \(d\), denote its inner sum at outer index \(m\) by \(B_{m-1}\), so the summand in the outer series is \(\epsilon_1^m B_{m-1}/m^{s_1}\). For \(d=1\), \(B_{m-1}=1\). In general, since \(n^{s_i}\ge n\), absolute values give
\[
 |B_{m-1}|=O((1+\log m)^{d-1}),\qquad
 |B_m-B_{m-1}|=O((1+\log m)^{d-2}/m)\quad(d\ge2).
\]
The increment fixes the first inner index to \(m\); each remaining index contributes at most a harmonic sum. For \(s_1\ge2\), the sums of absolute values of the outer tails are \(O((1+\log N)^{d-1}/N)\), by summing the logarithmic bound against \(m^{-2}\). In the other admissible case, \(s_1=1\) and \(\epsilon_1=-1\). Consecutive differences of \(B_{m-1}/m\) are \(O((1+\log m)^{d-1}/m^2)\), by the two displayed bounds, including the constant inner sum when \(d=1\). Summation by parts with the bounded partial sums of \((-1)^m\) gives the same \(O((1+\log N)^{d-1}/N)\) bound for the tail. This proves the claimed convergence and in particular
\begin{equation}\label{eq:tail}
 Z_N(w)-Z(w)=O((N+1)^{-1/2})
 \qquad(w\text{ admissible}).
\end{equation}
It also proves \(I_t(w)-Z(w)=O((1-t)^{1/4})\). Indeed, in \eqref{eq:abel} the weights \((1-t)t^N\) sum to \(1\). The range \(N<(1-t)^{-1/2}\) contributes \(O((1-t)^{1/2})\) by boundedness, and the remaining range contributes \(O((1-t)^{1/4})\) by \eqref{eq:tail}.

At finite cutoff, \(Z_N(u*v)=Z_N(u)Z_N(v)\) for all words of \(H^1\) by ordering or merging the summation indices. At \(t<1\), \(I_t(u\shprod v)=I_t(u)I_t(v)\) by partitioning the integral of the product according to the order of the integration variables. For admissible inputs, taking limits recovers the finite comparisons stated in Section~\ref{sec:setup}. For the mixed comparison, \(Z_N(b)=\sum_{m=1}^N 1/m=:h_N\) and \(I_t(b)=-\log(1-t)=:\ell(t)\). Thus for admissible \(v\),
\[
 I_t(b\shprod v)=\ell(t)I_t(v)=\ell(t)Z(v)+o(1)
 \quad\text{as }t\uparrow1 .
\]
On the stuffle side, \eqref{eq:abel} and the finite cutoff multiplication give
\[
 I_t(b*v)=\ell(t)Z(v)
     +(1-t)\sum_{N\ge0}t^N h_N\bigl(Z_N(v)-Z(v)\bigr).
\]
Here we used \((1-t)\sum_{N\ge0}t^Nh_N=\ell(t)\), which is \eqref{eq:abel} for \(b\). The sequence \(h_N(Z_N(v)-Z(v))\) tends to zero by \eqref{eq:tail} and \(h_N=O(1+\log(N+1))\). Its weighted sum tends to zero: a finite initial segment has weight tending to zero, and past any sufficiently large index every summand value is arbitrarily small. The two expressions for \(I_t\) therefore differ by \(o(1)\). Since \(D(v)\) is admissible term by term after cancellation, this difference tends to \(Z(D(v))\). This proves \(Z(D(v))=0\).

\section{Independent integer verification of the two functionals}\label{sec:enumeration}

\subsection{Weight eight}

This check starts with \eqref{eq:polynomials} and \eqref{eq:P}. Represent a polynomial by its list of words and integer coefficients. To multiply, concatenate each pair of words and add the product of their coefficients to the entry for that concatenation. To apply \(\partial_f\), replace one \(y\) at a time by \(yf-fy\) and sum. These operations determine the coefficient array of \(P\).

The product recursions for this check are \eqref{eq:shuffle-rec} on \(x,y\) and \eqref{eq:stuffle-rec} on positive block indices, with merge \(i+j\). Equivalently, for nonempty inputs, recurse after taking either first entry, with a third branch after taking and merging both first entries for stuffle. Whenever an input is empty, output the other one unchanged. A product value is the sum of \(\coeff{P}{w}\) over all branches, including repeated outputs. With total weight eight the enumeration is as follows.
\begin{enumerate}
\item For each \(i=1,\ldots,7\), generate all \(2^i\) binary words of length \(i\) and all \(2^{8-i}\) binary words of length \(8-i\). Sum the coefficients on their shuffle outputs for each ordered pair. There are \(7\cdot2^8=1{,}792\) pairs, and every sum is zero.
\item In each split use all positive compositions of \(i\) and \(8-i\). To generate the compositions of \(m\), take each possible first part \(1\le j\le m\) and append a composition of \(m-j\), starting with the empty composition of zero. Every composition of \(m>0\) is given by the choice of breaks among \(m-1\) slots, so there are \(7\cdot2^6=448\) ordered pairs. Evaluate the stuffle output by expanding a block \(j\) to \(x^{j-1}y\). Every sum is zero.
\end{enumerate}
In the coefficient array the value at \(x^5yxy\) is \(4\). The calculation exhausts all pairs of total weight eight, including leading blocks of exponent one. In every other total weight the pairings vanish by homogeneity. It therefore verifies \eqref{eq:shuffle-zero}--\eqref{eq:coefficient} without the bracket closure theorem.

\subsection{Weight eleven}

Expand \eqref{eq:zhao-F} by concatenation and the three-letter derivation to obtain the \(3^{11}\) coefficients of \(F\). Comparing the two projections term by term gives agreement at all \(2^{11}\) binary words. The pairings on \(u,v\) are \(57316,0\), both by word expansion and by encoding the signed indices in \eqref{eq:six-term}. The recursions \eqref{eq:shuffle-rec} and \eqref{eq:stuffle-rec} give an independent test of the product identities. In each split \(j+(11-j)\) with \(1\le j\le10\), the number of ordered shuffle input pairs is \(3^j3^{11-j}\). For stuffle, each input of weight \(k\) is any word ending in a sign letter, giving \(2\cdot3^{k-1}\) choices. The ten splits therefore give \(1{,}771{,}470\) shuffle pairings and \(787{,}320\) stuffle pairings, all zero. All other total weights give zero by homogeneity.

\section{The finite quotient and the Data Mine comparison}\label{sec:reproduce}

\subsection{The rational comparison}

Start with \(q_{(-1)}=T_{(-1)}\). For each weight, enumerate admissible integral words, decode them using \eqref{eq:encoding}, and enumerate unordered pairs of complementary weights. Calculate their \(q_u q_v\) by ordinary polynomial multiplication. Form the matrix described before \eqref{eq:upper-dim}. Use the selected word columns last among word columns and then the product columns. For either modulus, solve the homogeneous linear system by row reduction and take a basis with the identity on those selected rows. If the returned basis is in another normalization, right-multiply its basis matrix by the inverse of its restriction to the selected coordinates. The implementation uses \texttt{python-flint} \cite{PythonFlint}.

For an entry with residues \(r_1,r_2\) modulo the two primes \(p_1,p_2\), the combined residue is the least nonnegative integer congruent to
\[
 r_1 + p_1\bigl((r_2-r_1)p_1^{-1}\bmod p_2\bigr)
 \pmod{p_1p_2}.
\]
Given this residue \(r_0\) and \(M=p_1p_2\), run the Euclidean algorithm on \((M,r_0)\), tracking at each step the coefficient of \(r_0\) in the remainder. Take the first remainder \(a\le \lfloor\sqrt{M/2}\rfloor\), with its coefficient \(c\) of \(r_0\). Use \(a/c\) as the candidate when \(0<|c|\le\lfloor\sqrt{M/2}\rfloor\). Clear denominators in the candidate word images and product targets, and perform the integer tests in Section~\ref{sec:comparison}, checking all shuffles. Then calculate the distribution rows by \eqref{eq:differences} with the same word images and take their rational rank. Repeat using the verified \(q_w\) in the next weight. This gives both the rank bounds and the substitution checks used in the proof.

\subsection{Reading the Data Mine calculation}\label{sec:bbv}

\subsubsection{The equations before doubling}

The 2002 Lille paper cited by BBV takes the ideal for stuffle in its list alphabet. On \(H^0\), the ideals for the two products agree. Indeed \(a*b-a\shprod b\) lies in the span of the finite differences in \eqref{eq:generators} for \(a,b\in H^0\), by bilinearity and the common unit. If an ideal for either product contains all these differences, multiplication of its elements by that product and subtraction of a finite difference show it is stable under the other product. This proves equality of the two admissible ideals with the mixed generators included. For the full stuffle algebra \(H^1\), Lemma~\ref{lem:contraction} gives the polynomial extension in \(b\); taking its constant term gives the same contraction argument as for shuffle. Thus the two full constructions give the same ideal of admissible relations \cite[Theorem~3.3, eq.~(11) and \S3.4]{Lille2002}.

BBV use \(dt/(1+t)\) for the negative letter in their iterated integrals \cite[eqs.~(2.3)--(2.4), arXiv v2 PDF pp.~4--5]{BBV}. Our negative letter has form \(-dt/(1+t)\). For an admissible integral word \(w\) with \(k\) negative letters, the values at \(1\) satisfy
\[
 H_{\rm BBV}(w)=(-1)^k Z(w).
\]
The same sign conversion holds for every word of \(H^1\) when the integrals are stopped at \(0<t<1\). This allows the mixed comparison to be converted before the divergent terms cancel, as in Appendix~\ref{sec:evaluation}.
Their solver converts these integral words to strict sums, with summation indices strictly decreasing, before applying stuffle, then converts back. With both doubling loops removed, inspection of the driver shows three equation families. It enumerates all stuffles of admissible inputs and finite shuffles with a depth-one input. When the single divergent letter occurs in a shuffle, the solver calculates the product by stuffle. The difference is \(D(v)\) up to the overall choice of sign. The weight-eight counts \(4{,}230\), \(1{,}931\) and \(972\) are the three equation counts of Table~\ref{tab:ranks} \cite[arXiv v2 PDF pp.~5, 26, 29--30 and 32]{BBV}, \cite[driver lines 105--276 and solver lines 111--185]{BBVcode}.

\subsubsection{Isolating the one doubling equation}

In the ordinary doubling loop, the integral word with exponents \((6,2)\) and both signs positive is \((0,0,0,0,0,1,0,1)\).

Write \(H_{a,c}=H_{\rm BBV}(0,0,0,0,0,a,0,c)\). Our rerun of the public driver with equation printing enabled gives the equation with left-hand side
\[
 F_2=64H_{-1,-1}-64H_{-1,1}-64H_{1,-1}+63H_{1,1}.
\]
In \eqref{eq:R}, the two integral letters of \(w_{\epsilon,\eta}\) have signs \(a=\epsilon\) and \(c=\epsilon\eta\). These pairs \((a,c)\) run over the four possibilities. The coefficient of \(-R\) is \(63\) for \((a,c)=(1,1)\) and \(64\) at each other pair. The conversion \(H_{\rm BBV}(w)=(-1)^kZ(w)\) changes the signs of the two terms with exactly one negative integral letter, giving the displayed equation.

In these weight-eight runs the driver reads fixed tables of lower weights \cite[driver lines 46--54 and the lower-weight tables]{BBVcode}. We compare the lower-weight entries with the independently computed polynomials from Section~\ref{sec:comparison}, and they agree coefficient by coefficient after sign conversion.

The run with both doubling loops deleted has one extra weight-eight variable. It is \(H_{-1,-1}\), with signed series index \((-6,2)\). In the coordinates of Table~\ref{tab:variables}, its polynomial contains \(T_{(6,2)}\) with coefficient \(9/49\). The nonzero coefficient makes the replacement of \(T_{(6,2)}\) by \(H_{-1,-1}\) an invertible change of coordinates. Substituting this polynomial verifies all \(2{,}916\) formulas against the rational model before imposing distribution. In the no-doubling output the coefficient of the extra variable in the four values with signed indices \((6,2)\), \((6,-2)\), \((-6,2)\), \((-6,-2)\) is respectively \(49/9,6,1,1\). Its coefficient in the difference \(R\) is
\[
 \frac{49}{9}-64\left(\frac{49}{9}+6+1+1\right)=-855.
\]
Thus the single equation eliminates that coordinate.

We also ran the public driver with only the \((6,2)\) equation retained. We filtered the ordinary doubling loop to keep the single word \((0,0,0,0,0,1,0,1)\) and deleted the generalized doubling loop. In each output, the first expression for \texttt{FF} lists the reductions. After removing whitespace, that expression, containing all \(2{,}916\) reductions, is identical for the filtered run, the unfiltered run and the published log. The separate comparison against the rational model translates signs to the series convention of \eqref{eq:encoding} and checks each polynomial coefficient with exact fractions \cite[driver lines 277--346, solver lines 190--209 and the weight-eight log]{BBVcode}.

\section*{AI assistance}
OpenAI Codex was used for literature searches, for developing and checking the mathematical arguments, for drafting and editing the manuscript, and for formalizing the weight-eight counterexample in Lean.

\end{document}